\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{iftex}
\ifXeTeX
\usepackage{unicode-math}
\newfontfamily\monofb{latinmodern-math.otf}
\newXeTeXintercharclass\fbclass
\def\fb#1{\XeTeXcharclass"#1=\fbclass}
\fb{03B3}\fb{03C0}\fb{211D}\fb{2200}\fb{2203}\fb{2208}\fb{2227}\fb{222B}\fb{2264}\fb{27EA}\fb{27EB}
\XeTeXinterchartoks 0 \fbclass = {\begingroup\monofb}
\XeTeXinterchartoks 4095 \fbclass = {\begingroup\monofb}
\XeTeXinterchartoks \fbclass 0 = {\endgroup}
\XeTeXinterchartoks \fbclass 4095 = {\endgroup}
\catcode`₀=13 \def₀{\textsubscript{0}}
\catcode`₁=13 \def₁{\textsubscript{1}}
\else
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb}
\ifPDFTeX
  \usepackage[utf8]{inputenc}
  \def\uc#1#2{\DeclareUnicodeCharacter{#1}{#2}}
\else
  \def\uc#1#2{\begingroup\lccode`\~="#1\lowercase{\endgroup\def~}{#2}\catcode"#1=13 }
\fi
\uc{03B3}{\ensuremath{\gamma}}
\uc{03C0}{\ensuremath{\pi}}
\uc{2016}{\ensuremath{\Vert}}
\uc{2022}{\ensuremath{\bullet}}
\uc{2080}{\textsubscript{0}}
\uc{2081}{\textsubscript{1}}
\uc{211D}{\ensuremath{\mathbb{R}}}
\uc{2192}{\ensuremath{\to}}
\uc{2200}{\ensuremath{\forall}}
\uc{2203}{\ensuremath{\exists}}
\uc{2208}{\ensuremath{\in}}
\uc{2227}{\ensuremath{\wedge}}
\uc{222B}{\ensuremath{\int}}
\uc{2264}{\ensuremath{\le}}
\uc{27EA}{\ensuremath{\langle\!\langle}}
\uc{27EB}{\ensuremath{\rangle\!\rangle}}
\fi
\usepackage{hyperref}
\hypersetup{colorlinks=true, linkcolor=black, citecolor=black, urlcolor=black}

\newcommand{\code}[1]{\texttt{#1}}
\title{A Lean Proof of the Sharp Endpoint Bound for Plane Paths of Average Curvature at Most 1}
\author{Gawain E. Kang\\[2pt]
\small Daniel Guggenheim School of Aerospace Engineering\\
\small Georgia Institute of Technology, Atlanta, GA, USA\\
\small \href{mailto:gawain@gatech.edu}{gawain@gatech.edu}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
MathOverflow question 337612 asks for a lower bound on the endpoint distance of a plane path of length $l$ with average curvature at most 1: its unit tangent turns by at most $s-t$ between arclength parameters $t<s<t+\pi$. The sharp answer is $2\sin(l/2)$ for $l\le 2\pi$ and $0$ for $l>2\pi$. A Lean~4 file of 169 lines states this answer as one \code{IsLeast} theorem over Mathlib and proves it with no unproved step (\code{sorry}). The theorem takes paths defined on all of $\mathbb{R}$; the reduction from the paths on $[0,l]$ of the question is an informal step that Lean does not check. Every circle of radius $r\ge 1$ satisfies the condition, as its tangents at $t<s<t+\pi$ meet at angle $(s-t)/r$; radius 1 attains the bound for $l\le 2\pi$ and radius $l/(2\pi)$ for $l>2\pi$. The lower bound is the projection argument of Chern's proof of Schur's comparison theorem: for $l<2\pi$, with $u$ the unit tangent at $l/2$, $\langle u,\gamma'(s)\rangle\ge\cos(s-l/2)$, and integrating gives $\langle u,\gamma(l)-\gamma(0)\rangle\ge 2\sin(l/2)$. The definition of admissible paths uses one derivative and Mathlib's unoriented angle, so it needs no curvature. The result is classical, and a web search in November 2026 found no earlier formalization of it in Lean, Isabelle or Coq (Rocq).
\end{abstract}

\section{Introduction}
Let $\gamma$ be a $C^1$ plane path parametrized by arclength on $[0,l]$. MathOverflow question 337612 \cite{mo} calls $\gamma$ of average curvature at most 1 when, for all $t<s<t+\pi$, the angle between $\gamma'(t)$ and $\gamma'(s)$ is at most $s-t$, and asks for a lower bound on $\lVert\gamma(l)-\gamma(0)\rVert$. The term comes from Dubins \cite{dubins}, whose shortest paths under a constraint on average curvature model a vehicle with a minimum turning radius. The asker's own answer on the same page, answer 338192, argues for the bound when $l\le 2\pi$ from Lemmas 6.1 and 6.2 of Eriksson-Bique, Kirkpatrick and Polishchuk \cite{ekp} on discrete Dubins paths, with the law of cosines on the chords of the two halves of $\gamma$. Its text bounds the chord of the first half by $2\sin(l/4)$, the value Lemma 6.1 gives for a half of length $l/2$, but its chain of inequalities uses $2\sin(l/2)$ for both halves. With $\sin(l/4)$ in both places the chain gives $\lVert\gamma(l)-\gamma(0)\rVert^2\ge 8\sin^2(l/4)(1+\cos(l/2))=4\sin^2(l/2)$, so the conclusion of the answer, $\lVert\gamma(l)-\gamma(0)\rVert\ge 2\sin(l/2)$, is correct.

The sharp answer is $2\sin(l/2)$ for $0\le l\le 2\pi$, attained by an arc of the unit circle, and $0$ for $l>2\pi$, attained by a closed circle of radius $l/(2\pi)>1$. Kusner and Sullivan \cite[Lemma~5.1]{ks} state the lower bound for curves of curvature at most 1 and points at arclength distance at most $2\pi$, and prove it by projecting onto the tangent at the arclength midpoint. They note that it is a special case of Schur's comparison theorem \cite{schur,chern}, which Sullivan states for curves of finite total curvature \cite[Thm.~5.1]{sullivan}: an arc whose total curvature on every subarc is at most that of the corresponding subarc of a plane arc of the same length, convex together with its chord, has its endpoints at least as far apart. An arc of the unit circle of length $l$ is convex together with its chord when $l\le 2\pi$. The angle condition bounds the total curvature of $\gamma$ on $[t,s]$ by $s-t$, the total curvature of the unit circle: total curvature is the supremum, over partitions, of the sums of the angles between consecutive tangents, and by Section~2 each of these angles is at most the gap between its parameters. 

The file \code{Mo337612.lean} proves the answer as the theorem \code{main}, over Mathlib \cite{mathlib} in Lean~4 \cite{lean4}. It has 169 lines, 37 of them the module docstring. With Lean v4.37.0-rc1 and the Mathlib tag of the same name, \code{lake build Formal.Mo337612} checks it in 12~s on an Apple M3 laptop (8 cores, 24~GB). The proof has no \code{sorry}, and \code{\#print axioms} lists \code{propext}, \code{Classical.choice} and \code{Quot.sound}. 

Web searches in November 2026 for formalizations in Lean, Isabelle and Coq (Rocq), including the Isabelle Archive of Formal Proofs, found none of this bound or of Schur's comparison theorem. Mathlib does not define the curvature of a plane curve: pull request \#36731 \cite{pr}, which adds the Frénet frame and the signed curvature of plane curves, was open on 28 November 2026. The nearest Lean work on plane curves found in the search is Samarakkody's formalization of the isoperimetric inequality in the plane \cite{iso}. 

Lean checks the exact answer for every $l\ge 0$: the theorem gives the value $0$ for $l>2\pi$ and covers $l=2\pi$, where the endpoints lie at distance $\pi$ from the midpoint and the hypothesis does not apply to them. Its class of paths is the one in the question, and the extension of a path on $[0,l]$ to $\mathbb{R}$ is the only step that Lean does not check. For formalization, the statement gives a way to write a comparison bound of this kind in Mathlib with one derivative and the unoriented angle, before Mathlib defines the curvature of a plane curve.

\section{The Formal Statement}
\code{Admissible} encodes the conditions of the question, and \code{main} states the answer; the speed and angle conditions apply on $[0,l]$ only.
\begin{verbatim}
def Admissible (l : ℝ) (γ : ℝ → EuclideanSpace ℝ (Fin 2)) : Prop :=
  ContDiff ℝ 1 γ ∧
  (∀ t ∈ Set.Icc 0 l, ‖deriv γ t‖ = 1) ∧
  ∀ t ∈ Set.Icc 0 l, ∀ s ∈ Set.Icc 0 l, t < s → s < t + π →
    InnerProductGeometry.angle (deriv γ t) (deriv γ s) ≤ s - t

theorem main (l : ℝ) (hl : 0 ≤ l) :
    IsLeast {d | ∃ γ, Admissible l γ ∧ d = ‖γ l - γ 0‖}
      (if l ≤ 2 * π then 2 * Real.sin (l / 2) else 0)
\end{verbatim}

The plane is \code{EuclideanSpace ℝ (Fin 2)}, with the Euclidean norm and inner product. The path is a map on all of $\mathbb{R}$ and is $C^1$ there, so \code{deriv γ} is the two-sided derivative at every point, including $0$ and $l$. A $C^1$ path on $[0,l]$ extends to $\mathbb{R}$ along its end tangents, so the class of paths is the one in the question; the docstring states this extension, and the file does not prove it.

Unit speed, $\lVert\gamma'(t)\rVert=1$ on $[0,l]$, makes $l$ the length of $\gamma$ without a definition of arc length. The angle is Mathlib's unoriented angle, $\arccos\bigl(\langle x,y\rangle/(\lVert x\rVert\lVert y\rVert)\bigr)$, with values in $[0,\pi]$. The condition therefore involves $\gamma'$ only: the file has no second derivative and no curvature. For $s-t\ge\pi$ the condition holds for any two vectors, since the angle is at most $\pi$, so the bound $s<t+\pi$ taken from the question leaves the class unchanged.

The question asks for a bound, so the statement carries its sharp value. \code{IsLeast S v} says that $v\in S$ and that $v$ is a lower bound of $S$, where $S$ is the set of endpoint distances of admissible paths of length $l$. A statement of the lower bound alone would also hold for every smaller $v$; \code{IsLeast} fixes $v$. At $l=2\pi$ both branches of the \code{if} give $0$, so the strict and the non-strict comparison in the \code{if} give the same value.

\section{Attainment by Circles}
The circle of radius $r$ about the origin, parametrized by arclength, is
\begin{verbatim}
noncomputable def circ (r t : ℝ) : EuclideanSpace ℝ (Fin 2) :=
  (r * cos (t / r)) • e₀ + (r * sin (t / r)) • e₁
\end{verbatim}
where \code{e₀} and \code{e₁} are the standard basis vectors \code{EuclideanSpace.single i 1}. The \code{HasDerivAt} rules for $\cos$, $\sin$ and scalar multiplication give its derivative $-\sin(t/r)\,e_0+\cos(t/r)\,e_1$ for $r\ne 0$ (\code{hasDerivAt\_circ}), a unit vector. Two such vectors at $t<s<t+\pi$ have inner product $\cos\bigl((s-t)/r\bigr)$. Unfolding the angle and applying \code{Real.arccos\_cos}, valid as $0\le (s-t)/r<\pi$, gives the angle $(s-t)/r$. For $r\ge 1$ this is at most $s-t$, and \code{circ\_admissible} proves \code{Admissible l (circ r)} for every $l$. 

Two radii give the two branches of the answer. For $r=1$, $\gamma(l)-\gamma(0)=(\cos l-1)\,e_0+\sin l\,e_1$. Its squared norm is $4\sin^2(l/2)$ by the double-angle formulas, and \code{circ\_one\_dist} takes the square root using $\sin(l/2)\ge 0$ for $0\le l\le 2\pi$. For $l>2\pi$ the radius $l/(2\pi)$ exceeds 1, and the path is back at its start at $t=l$, since $l/r=2\pi$ (\code{circ\_closed}).

The inner products and norms go through two lemmas: \code{inner\_e} computes $\langle a e_0+b e_1, c e_0+d e_1\rangle = ac+bd$ by \code{simp} with \code{EuclideanSpace.inner\_single\_left}, and \code{norm\_e\_sq} derives the squared norm from it. The attainment part, lines 52--108, takes 57 of the 169 lines.

\section{The Lower Bound}
Let $0\le l<2\pi$, $m=l/2$ and $u=\gamma'(m)$. For $s\in[0,l]$, $|s-m|\le l/2<\pi$, so the hypothesis, applied to the pair $(m,s)$ or $(s,m)$, gives $\angle(u,\gamma'(s))\le|s-m|$. Both sides lie in $[0,\pi]$, where $\cos$ decreases, and both vectors are unit vectors, so $\langle u,\gamma'(s)\rangle=\cos\angle(u,\gamma'(s))\ge\cos(s-m)$. Then
\[
\lVert\gamma(l)-\gamma(0)\rVert \ge \langle u,\gamma(l)-\gamma(0)\rangle = \int_0^l \langle u,\gamma'(s)\rangle\,ds \ge \int_0^l \cos(s-m)\,ds = 2\sin(l/2).
\]
This is the projection argument of Chern's proof of Schur's theorem \cite[p.~36]{chern}, which Kusner and Sullivan use for Lemma~5.1 of \cite{ks}, with the unit circle as the comparison arc: the tangent of a circular arc at its midpoint is parallel to its chord. 

The lemma \code{lower\_bound} follows these steps in 39 lines (110--148). The pointwise bound splits on \code{lt\_trichotomy m s}. For $m<s$ the hypothesis applies as stated, for $s<m$ it applies after \code{angle\_comm}, and for $s=m$ \code{angle\_self} gives $0$. \code{Real.cos\_le\_cos\_of\_nonneg\_of\_le\_pi} turns the angle bound into the cosine bound, and \code{cos\_angle} with the two unit norms turns the cosine into the inner product. The fundamental theorem of calculus, \code{intervalIntegral.\allowbreak integral\_eq\_sub\_of\_hasDerivAt}, needs the derivative of $s\mapsto\langle u,\gamma(s)\rangle$ and the integrability of $s\mapsto\langle u,\gamma'(s)\rangle$, which is continuous as $\gamma$ is $C^1$. \code{intervalIntegral.integral\_mono\_on} compares the two integrals, and \code{integral\_comp\_sub\_right} with \code{integral\_cos} evaluates the cosine integral. The first inequality is \code{real\_inner\_le\_norm} with $\lVert u\rVert=1$. The final chain is a \code{calc} block:
\begin{verbatim}
calc 2 * sin (l / 2) = ∫ s in (0 : ℝ)..l, cos (s - m) := hcos.symm
  _ ≤ ∫ s in (0 : ℝ)..l, ⟪u, deriv γ s⟫ := hmono
  _ = ⟪u, γ l - γ 0⟫ := by rw [hftc, inner_sub_right]
  _ ≤ ‖u‖ * ‖γ l - γ 0‖ := real_inner_le_norm _ _
  _ = ‖γ l - γ 0‖ := by rw [hu, one_mul]
\end{verbatim}

With \code{apply}, Lean infers the function in the fundamental theorem as \code{fun \{l\} => ⟪u, γ l⟫}, with an implicit binder, and the same \code{simpa} closes the derivative goal. The file passes \code{(f := fun x => ⟪u, γ x⟫)} to \code{refine}, so the goal shows the function as written. The derivative written as the composition of \code{innerSL ℝ u} with $\gamma$ does not close after \code{simp}, while \code{HasDerivAt.inner} with a constant first factor does.

The theorem \code{main} joins the parts in 15 lines. For $l=2\pi$ the endpoints $s=0$ and $s=l$ lie at distance $\pi$ from $m$, where the hypothesis, stated for $s<t+\pi$, does not apply. The bound there is $2\sin\pi=0$, and \code{main} closes the case with \code{norm\_nonneg}, as it does for $l>2\pi$. Using the bound $\angle\le\pi$ at these two endpoints would remove the case split.

The proof of \code{lower\_bound} uses no coordinates, only norms, inner products and Mathlib's angle, which exist in every real inner product space. Its statement fixes the plane through \code{Admissible}, as the question does. Schur's theorem holds in $\mathbb{R}^n$ \cite{sullivan}, and the same argument applies there.

\section{Limitations}
The theorem is a known result; the file adds a machine-checked proof of it. Every lemma is local to the file and stated for the plane, so none of them is ready for Mathlib as it stands. The statement covers plane paths given on all of $\mathbb{R}$, and the file does not formalize the reduction from paths on $[0,l]$. For a $C^2$ unit-speed path, $\lVert\gamma''\rVert\le 1$ implies the angle condition. The file does not state this link, which current Mathlib can express with \code{deriv (deriv γ)}, without the curvature of pull request \#36731 \cite{pr}. The search for earlier formalizations covered web search results and the Isabelle Archive of Formal Proofs, so it would miss Lean code that search engines do not index.

\section*{Declarations}
\textbf{Supplementary material.} The Lean file \code{Formal/Mo337612.lean} (169 lines, Lean v4.37.0-rc1, Mathlib v4.37.0-rc1) is in \url{https://github.com/IOLIBRI/mo337612-lean}, tag \code{v1.0} (commit \code{0f6443e}).\\
\textbf{Funding.} None.\quad \textbf{Competing interests.} None.\quad \textbf{Ethics.} No human or animal subjects.\\
\textbf{Author contributions.} G.~E.~Kang is the sole author.

\end{document}